\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Quadratic descent and undecidable cubic surfaces},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Quadratic descent and undecidable cubic surfaces}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a finitely generated extension of the integers
on which every single quadratic equation over the rationals
has the same solvability as over the integers.
Two specialisations have complementary denominators, and
a norm calculation joins them on a ternary quadric.
Over the same ring a fixed family of cubic surfaces encodes
every computably enumerable set by a polynomial-time reduction.
A coefficient of order three tests divisibility between codes
of nearly the original bit length.
A second construction gives the same boundary between degrees
two and three for plane curves with a longer input.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The representation theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} allows many variables.
Grunewald and Segal~\cite{GS68} give an algorithm for a single
quadratic equation over the integers without a bound on their
number. Sun and Xie~\cite{SX} address a different restriction,
the number of unknowns over the integers, with no degree
bound. We change the ring, asking how closely a solvable
quadratic problem can coexist with undecidability in degree
three. The variables below range over rational functions.
The polynomial coefficients on the undecidable side are
ordinary integers.

\begin{definition}
For a number field \(K\), say that \(\mathcal O_K\subset A
\subset K(S)\) has quadratic descent if each polynomial
over \(K\) in finitely many variables of total degree at most
two has a zero in \(A\) exactly when it has one in
\(\mathcal O_K\). Write \(W_i\) for the computably enumerable
set of index \(i\) in a fixed effective enumeration.
\end{definition}

The first family makes the cusp calculation explicit. The
second needs one more order in a local expansion but keeps
the coefficient length small. Figure~\ref{fig:q81} shows
why changing the ring is significant in both directions.

\begin{restated}{th:quadrics81}
There are explicit finitely generated domains
\[
 \mathcal O_K\subset A_K\subset B_K=\mathcal O_K[S,1/F(S)]
 \subset K(S)
\]
for every number field \(K\) of degree prime to seven,
with common defining data, fraction field \(K(S)\),
constant ring \(\mathcal O_K\) and normalisation \(B_K\).
\begin{enumerate}
\item For every polynomial \(P\) over \(K\) of total degree
at most two in any finite number of unknowns,
\[
            P=0\text{ has a point over }A_K
      \iff P=0\text{ has a point over }\mathcal O_K .
\]
\item Given an index \(i\) for a computably enumerable
set \(W_i\) and an input \(e\ge0\), put
\[
                 w=1+(i+e)^2+i,\qquad u=25\cdot4^w .
\]
There are fixed integer polynomials in \(u\) and
\(a=2,3,4\) unknowns, of degrees \(3,3,4\) respectively
in the unknowns, such that each specialised equation has a
solution over any ring \(A_\Q\subseteq R\subseteq A_K\)
exactly when \(e\in W_i\). Each has a \(B_\Q\)-point for
every input and no \(\mathcal O_K\)-point at any input.
\item Each hypersurface is rational and geometrically
integral, with normalisation
\(\mathbb G_m\times\mathbb A^{a-2}\). Its points over
\(A_K\) are smooth on the generic fibre. When they exist,
already its \(A_\Q\)-points are Zariski dense.
There is no nonzero constant translation direction.
For \(a=3\) there is no nontrivial additive group action
over an algebraic closure.
\end{enumerate}
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3em,row sep=1.35em]
 {\mathcal O_K}\arrow[r,hook]&{A_K}\arrow[r,hook]&{B_K}\\
 \text{no inputs}&\text{precisely } e\in W_i&\text{all inputs}
\end{tikzcd}
\caption{Inputs admitting points for the constructed equations.
The first two rings agree for every single quadratic equation.}
\label{fig:q81}
\end{figure}

For example \(K=\Q(\sqrt{-1})\) has degree two.
The denominator sets at the two specialisations lie over
the primes of \(121(2+3\cdot2857)^2\) and \(10\cdot2857\),
respectively. Their gcd is one, but this alone would not
control orbits on a ternary quadric.

\begin{restated}{th:short81}
For \(a=3,4\) there is a second choice of rings in
Theorem~\ref{th:quadrics81}, common to both dimensions, with
the same quadratic descent in every dimension. There are fixed
polynomials \(H_a(p,\mathbf x)\) over \(\Z\), of degrees
\(3,4\) respectively in the unknowns and at most two in \(p\),
and a positive integer code \(p=p(i,e)\) computable in polynomial
time in the binary length of the pair, such that
\[
 H_a(p(i,e),\mathbf x)=0\text{ has an }R\text{-point}
             \iff e\in W_i\qquad(A_\Q\subseteq R\subseteq A_K).
\]
The geometric and point assertions of
Theorem~\ref{th:quadrics81}(ii),(iii) persist.
For fixed \(i\) and \(l\) the binary length of \(e+1\),
the bit length of \(p\) is at most
\(l+\log_2 l+O_i(\log\log(4l))\).
\end{restated}

Here \(R\) and \(K\) have the same ranges for the second
choice of rings. For example \(i=e=0\) gives the four-bit
word \(1011\), so \(n=11\). The short code uses the prime
of index \(8\cdot4\cdot3^2=288\) among the primes outside
\(30q\). We also explain how to adapt the constants to
any prescribed finite collection of fields.
The final divisibility statement is
Corollary~\ref{cor:div81}. For comparison with the earlier
ruled equations see~\cite[Section 440]{Full56}.
\section[Quadratic descent in every dimension]{Quadratic descent in every dimension and dense cubic surfaces}
\label{sec:quadrics81}

Can a fixed extension of the integers preserve solvability
of every single quadratic equation and still encode arbitrary
computations in a cubic? A conic only tests a few units.
In more variables a ternary quadratic part creates a further
difficulty. Two specialisations can both have integral
coordinates at complementary sets of primes without lying
in the same orbit under integral approximation. We arrange
that every inverted factor has square values at both
specialisations. This removes the obstruction for all
ternary forms at once.

\begin{theorem}\label{th:quadrics81}
There are explicit finitely generated domains
\[
 \mathcal O_K\subset A_K\subset B_K=\mathcal O_K[S,1/F(S)]
 \subset K(S)
\]
for every number field \(K\) of degree prime to seven,
with common defining data, fraction field \(K(S)\),
constant ring \(\mathcal O_K\) and normalisation \(B_K\).
\begin{enumerate}
\item For every polynomial \(P\) over \(K\) of total degree
at most two in any finite number of unknowns,
\[
            P=0\text{ has a point over }A_K
      \iff P=0\text{ has a point over }\mathcal O_K .
\]
\item Given an index \(i\) for a computably enumerable
set \(W_i\) and an input \(e\ge0\), put
\[
                 w=1+(i+e)^2+i,\qquad u=25\cdot4^w .
\]
There are fixed integer polynomials in \(u\) and
\(a=2,3,4\) unknowns, of degrees \(3,3,4\) respectively
in the unknowns, such that each specialised equation has a
solution over any ring \(A_\Q\subseteq R\subseteq A_K\)
exactly when \(e\in W_i\). Each has a \(B_\Q\)-point for
every input and no \(\mathcal O_K\)-point at any input.
\item Each hypersurface is rational and geometrically
integral, with normalisation
\(\mathbb G_m\times\mathbb A^{a-2}\). Its points over
\(A_K\) are smooth on the generic fibre. When they exist,
already its \(A_\Q\)-points are Zariski dense.
There is no nonzero constant translation direction.
For \(a=3\) there is no nontrivial additive group action
over an algebraic closure.
\end{enumerate}
\end{theorem}

\begin{example}
Take \(w=1\). Then \(u=100\) and \(G=484\).
At the normalisation point used below the residue of \(X\)
modulo \(q\) is \(384^2/484\equiv 2\cdot1660\cdot100
\equiv 588\pmod{2857}\). The residue of \(Y\) is
\(384\cdot588\equiv89\pmod{2857}\).
These residues fix the choice of branch, independently of
whether the input is affirmative.
\end{example}

\begin{corollary}\label{cor:threshold81}
Over \(A_\Q\) with ordinary integer coefficients, solvability
of a single quadratic equation is decidable without a variable
bound. With exactly three unknowns the least undecidable degree
is three, even for geometrically integral hypersurfaces with
no additive action and dense solutions on positive instances.
With exactly two unknowns the least degree is also three.
\end{corollary}
\begin{proof}
For the quadratic decision use part (i) and Grunewald and
Segal~\cite{GS68}. For the negative result choose a fixed
computably enumerable complete set in part (ii).
Equality and enumeration in the ring are effective.
\end{proof}

The input substitution is exponential. It gives a computable
reduction and does not give polynomial dependence on \(e\).
The plane equation comes from Section~347 of~\cite{Full56}.
There the norm step required odd degree and the lower
bound concerned two variables. Compared with
Theorem~440.1 of~\cite{Full56} the two higher-dimensional degrees
drop by one, with a change of ring and of input convention.

\subsection{The ring and its two specialisations}

Use a fixed quadratic list \(Q_j(n_1,\ldots,n_m)=0\)
whose positive first coordinates are exactly
\(1+(i+e)^2+i\) with \(e\in W_i\). Use the classical
theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat}, with four squares to impose
nonnegativity and separate slots for gate outputs.
Require \(n_1\) to be one plus four squares and include
a free slot. The square root of the code minus one, rounded
down, gives \(i+e\) and hence determines \(i,e\).

Index the following factors from zero to \(m\). Set
\[
\begin{gathered}
 q=2857,\qquad T=qS,\qquad J=1+2T^d,\qquad s_i=3^i,\\
 (a_0,a_1,a_2,\ldots)=(25,4,1,\ldots),\qquad
 (b_0,b_1,b_2,\ldots)=(121,(2+3q)^2,1,\ldots),\\
 f_i=a_i+6JT^{s_i}+J^3\bigl(b_i-a_i+6T^{d_i-3d}\bigr),
                   \qquad F=\prod_i f_i .
\end{gathered}
\]
Here \(d>2s_m\) and the distinct \(d_i>3d\) are powers
of seven. All \(f_i\) are primitive in \(S\), since each
\(b_i\) is prime to \(6q\) and the leading coefficient
in \(T\) is \(48\). Their reciprocals in \(T\) are
Eisenstein at three, since \(3\mid b_i-a_i\).
They remain irreducible over \(K\) by the tower law.
Each is one modulo two and is \(b_i\) modulo \(q\)
in the \(S\)-coordinate. The polynomial \(J\) has odd
degree and its reciprocal is Eisenstein at two, so it
too remains irreducible over \(K\).

For integers \(n_0,\ldots,n_m\) set
\(L=\sum_i(6/a_i)n_iT^{s_i}\).
Choose rational linear forms \(\lambda_j\) on polynomials
of degree below \(d\) with
\[
       \lambda_j(L^2)=n_0^2 Q_j(n_1/n_0,\ldots,n_m/n_0)
\]
as polynomial identities. This is possible since the sums
\(s_i+s_l\) for unordered pairs, including repeats, are
distinct by base three. Define \(A_K\) by requiring elements
of \(B_K\) to have the following reduction over \(K\):
\begin{equation}\label{eq:jet81}
       \gamma+J^2 A\bmod J^3,\qquad
       \gamma\in K,\quad\deg A<d,\quad\lambda_j(A)=0
                          \quad\text{for every }j .
\end{equation}
The positive-order parts multiply to zero, so this is a ring.
The conductor contains \(J^3B_K\), giving the same fraction
field. The constant ring assertion follows by primitivity of
\(F\) at each finite prime. We have
\[
 B_K/J^3B_K\simeq\mathcal O_K[1/(10q)][T]/(J^3).
\]
Indeed \(2T^d=J-1\) is a unit, so two and \(q\) are units,
and \(f_0\equiv25\bmod J\) is invertible. Conversely all
\(f_i\) are units in the indicated quotient.
In this quotient the image of \(A_K\) contains every constant.
Consequently \(1,T,\ldots,T^{3d-1}\) span \(B_K\) over
\(A_K\). Normality of the localisation \(B_K\) proves the
normalisation claim. For effective finite generation, write
products of the module generators and the algebra generators
of \(B_K\) in this span by division and lifting.
The finitely many coefficients generate an algebra over
which the same list spans \(B_K\). Adjoin \(J^3\) times
the list and lifts of generators of the allowed quotient
algebra. These last generators come from the constants
and an integral kernel basis for the cleared linear equations
by flatness over \(\Z\). This gives \(A_K\).

Specialising any tuple in \(A_K\) at \(S=0\) and at a
root \(\xi\) of \(1+2(qS)^d\) in the \(S\)-line
gives two tuples \(P_0,P_1\) with entries respectively in
\[
  \mathcal O_K[1/F(0)],\qquad \mathcal O_K[1/(10q)] .
\]
In particular both are defined over \(K\). The denominator
sets are disjoint. The extra fact needed below is
\[
           f_i(0)=b_i,\qquad f_i(\xi)=a_i,
                    \qquad a_i,b_i\in K^{\times2},
\]
where evaluation of the factors uses the \(S\)-coordinate.
All three assertions matter for the descent.

\subsection{Joining the two values on a quadric}

Consider the affine equation
\begin{equation}\label{eq:quad81}
                 xy+Q(z)=c,\qquad c\ne0,
\end{equation}
over a characteristic-zero field \(k\), with \(Q\)
nondegenerate on the whole \(z\)-space, of positive rank.
Write \(B(z,v)=Q(z+v)-Q(z)-Q(v)\).
The transformations
\[
 (x,y,z)\longmapsto
       (x,y-B(z,v)-xQ(v),z+xv)
\]
and the analogous ones interchanging the roles of \(x,y\)
preserve the equation. Each depends polynomially on \(v\)
and is the identity at zero.

\begin{lemma}\label{lem:join81}
On points with \(x\ne0\), the orbit under these transformations
contains all points obtained by changing \(x\) by any
multiplicative factor in the subgroup generated by
\[
               1-Q(v)/c\ne0 \qquad(v\in k^{\dim Q})
\]
and prescribing \(z\) arbitrarily. For \(Q(z)=az^2\)
this group is the norm group for \(k(\sqrt{a/c})/k\),
interpreted as \(k^\times\) in the split case.
If \(k\) is a nonarchimedean completion of a number field
and \(\operatorname{rank}Q\ge2\), this group is \(k^\times\).
\end{lemma}

\begin{proof}
First set \(z=0\) at fixed \(x\), then change \(z\)
to \(v\) at fixed \(y=c/x\). This multiplies \(x\)
by \(1-Q(v)/c\). At the new nonzero \(x\) one may
reset \(z\) to zero. Inverses give the full subgroup.
In one dimension put \(b=a/c\). The generators are
\(1-bt^2\), norms of elements with constant coefficient one.
They generate every square \(s^2\), \(s\ne0\).
Choose \(t,u\) with \(1-btu=s\) avoiding zero norms of
\(1-t\sqrt b\) and \(1+u\sqrt b\), possible since \(k\)
is infinite. Multiply these two elements. The result is
\(s+(u-t)\sqrt b\), so dividing its norm by the norm of
\(1+((u-t)/s)\sqrt b\) gives \(s^2\). Every norm with nonzero constant
coefficient now belongs to the group, and an element with
zero constant coefficient and nonzero norm can first be
multiplied by \(1+t\sqrt b\) to give nonzero constant term.

In higher dimension take a nondegenerate binary subform.
Up to a scalar its nonzero values are a quadratic norm
group, possibly split. Over the given local field the group
of square classes has order at least four, by a uniformiser
and the unramified quadratic extension. By local reciprocity
\cite[Chapter~I, Theorem~1.1 and Corollary~1.2]{MilneCFT}
each nonsplit quadratic norm group has index two, and distinct
quadratic extensions give distinct norm groups. Thus the
subform represents at least two square classes. If one of
the corresponding one-dimensional groups for \eqref{eq:quad81}
is split we are done. Otherwise their two different index-two
subgroups generate \(k^\times\).
\end{proof}

\begin{lemma}\label{lem:norm81}
Suppose \(x,y,z\in K[S,1/F]\) satisfy \(xy+az^2=c\)
with \(ac\ne0\), and the specialisations at \(0,\xi\) are
\(K\)-valued with \(x(0)x(\xi)\ne0\).
Then \(x(\xi)/x(0)\) is a norm from \(K(\sqrt{a/c})\),
with the same convention in the split case.
\end{lemma}
\begin{proof}
Assume \(b=a/c\) is nonsquare. A monic irreducible factor
of \(x\) outside \(F\) is a zero, and \(bz^2=1\)
in its residue field. Hence that field contains
\(K(\sqrt b)\), so the polynomial splits into two conjugate
monic factors over \(K(\sqrt b)\). Indeed the minimal
polynomial of a root there has half the original degree.
Such a factor of \(x\) is a polynomial norm. The other
factors of \(x\) are powers of \(f_i\) and a constant.
On taking the quotient of the two values the constant
cancels and every \(f_i\) contributes a square. Thus the
quotient is a norm after passing to \(K(\xi)\).
Taking the norm back to \(K\) gives a quadratic norm
equal to the \(d\)-th power of the quotient by transitivity
in the compositum. Since \(d\) is odd and all squares are
norms, the quotient is itself a norm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quadrics81}(i)]
Starting with an \(A_K\)-point, complete squares and use
an invertible affine change over \(K\). We always require
integrality in the original coordinates. If a linear term
survives in a radical direction, solve for it polynomially.
A polynomial parametrisation with \(K\)-coefficients
containing both specialisations in its image gives an
integral point. Indeed at each of the finitely many primes
of its denominators approximate the parameters of a
specialisation with integral output. Keep all parameters
integral elsewhere. This is possible by the Chinese
remainder theorem for fractional ideals and gives integral
output everywhere. This also handles equations of degree
at most one.

We are left with a nondegenerate part \(q_0=c\) and free
coordinates. If the nondegenerate coordinates of our tuple
are constant, combine \(P_0,P_1\) affinely in the common
linear fibre, using weights summing to one divisible
respectively by sufficiently high powers of \(F(0)\)
and \(10q\). Otherwise the vector has a pole on the
projective line. At that pole its leading vector is a
nonzero isotropic vector for \(q_0\) over the residue field.
The pole is at infinity or at \(f_i=0\), so the residue
degree is odd. Hence \(q_0\) is isotropic over \(K\)
by odd-degree descent, whose elementary proof is in
Section~281 of~\cite{Full56}. For clarity, if an anisotropic
form becomes isotropic over an odd extension of least degree
\(r\), lift a nonzero isotropic vector to coprime polynomials
of maximum degree \(h<r\) at a primitive element. The form
on those polynomials has degree \(2h\) by anisotropy. Dividing
by the minimal polynomial gives a polynomial of odd degree
\(2h-r<r\). A root of an odd-degree irreducible factor gives
a nonzero isotropic vector in smaller odd degree, a contradiction.
Split off a hyperbolic plane, writing the equation as
\(xy+Q(z)=c\).

For \(c=0\) the cone admits simultaneous approximation at
all the finitely many denominator primes of the coordinate
change and its inverse. Here are the details. In rank two
the function tuple belongs to one of the two linear
components, and so do both specialisations. In higher rank
the open chart \(x\ne0\) is rational, and dense in the
local points of the cone. At \(x=0\) and a nonzero point,
apply the transformation fixing \(y\) with small parameter
to make \(x\) nonzero, since \(y\) and \(z\) cannot both
vanish. At the vertex take small points on the \(x\)-axis.
Use weak approximation on that chart and on the free
coordinates to obtain a \(K\)-point integral in the original
coordinates at those primes. Multiply the cone and free
coordinates by a common element of \(\mathcal O_K\)
sufficiently close to one there and clearing all other
denominators. The cone equation is preserved and the
result is integral in the original coordinates.

For \(c\ne0\) and rank two we have \(xy=c\), so
\(x=C\prod_i f_i^{n_i}\) in \(K[S,1/F]^\times\).
Its first-order term in \(J\) is a nonzero constant times
\(L\), unless all exponents vanish. Since \(x\) satisfies
\eqref{eq:jet81} over \(K\), it is constant. This reduces
to the earlier linear fibre case.

It remains to consider \(c\ne0\) in rank at least three.
We may suppose \(x(P_0)x(P_1)\ne0\), after applying
one common transformation fixing \(y\). For each point
the new \(x\) is a nonzero polynomial in the parameter,
since \(c\ne0\), and \(K\) is infinite.
In rank three Lemmas~\ref{lem:norm81} and~\ref{lem:join81}
join the two specialisations by polynomial transformations
over \(K\). In higher rank Lemma~\ref{lem:join81} joins
them over every finite completion. Free coordinates may
be translated independently.

Start with \(P_0\). Use a finite set of primes containing
its denominator primes and those of all fixed coefficients
of the changes of coordinates, the transformations and
their inverses. At these places choose the identity if
\(P_0\) is integral, and a word taking it to \(P_1\)
otherwise. Concatenate the finitely many words, setting
unused parameters to zero at each place. Approximate
the parameters simultaneously by elements of \(K\)
integral off the chosen set, again by the Chinese remainder
theorem for fractional ideals. At the chosen places the
output stays integral by openness. Elsewhere it is integral
by the polynomial formulas. This gives the desired
\(\mathcal O_K\)-point. The reverse inclusion is immediate.
\end{proof}

\subsection{Cubic and quartic equations with dense points}

Take \(M=2q\) and choose fixed integers \(\alpha,\beta\)
with
\[
   2\alpha\equiv\frac{96^2}{25\cdot121},\qquad
   2\beta\equiv\frac{96^3}{25^2\cdot121}\pmod q.
\]
One may take \(\alpha=1660,\ \beta=89\). Use the coordinates
\[
 X=q+2\alpha u+Mx,\quad Y=q+2\beta u^2+My,\quad
 V=Mv,\quad W=Mz .
\]
For two variables put \(V=W=0\), and for three put \(W=0\).
Define
\[
                 D=X+V+XW,\qquad B=Y-uXW.
\]
Our integer equation, including the displayed substitutions,
is
\begin{equation}\label{eq:umbrella81}
           B^2-XD(Y+uX+uV)=0 .
\end{equation}
In two variables this is \(Y^2-X^2Y-uX^3=0\).
In all cases put
\begin{equation}\label{eq:param81}
  t=U-u,\qquad X=t^2/U,\qquad
  Y=t(X+V)+t^2W,\qquad U\ne0.
\end{equation}
Indeed \(t^2=X(t+u)\), \(B=tD\) and
\(Y+uX+uV=B+uD\).

\begin{lemma}\label{lem:umbrella81}
For each stated \(u\), \eqref{eq:param81} is the
normalisation of \eqref{eq:umbrella81}. It is an isomorphism
where \(D\ne0\). The degrees are \(3,3,4\), and the geometric
claims about translations and additive actions in
Theorem~\ref{th:quadrics81} hold.
\end{lemma}
\begin{proof}
The change from \(Y\) to \(B\) is triangular. In \(B\)
the equation is monic quadratic of discriminant
\(D^2X(X+4u)\), a nonsquare in the rational function field
over the algebraic closure. Thus the hypersurface is
geometrically integral. The degrees follow by inspection,
using the term \(-X^2WY\) in four variables.
The inverse on \(D\ne0\) uses \(t=B/D\), and
\[
         U^2-(X+2u)U+u^2=0,\qquad u^2/U=X+2u-U.
\]
Thus the normal source is finite over the hypersurface.

Any additive action lifts to the normalisation and fixes
its invertible coordinate \(U\), by the argument of
Theorem~440.1 of~\cite{Full56}. Indeed the action composed with
normalisation lifts uniquely because the source is normal
after adjoining the action parameter and the map is dominant.
Uniqueness gives the action identities. A unit in that
polynomial ring is independent of the action parameter.
A constant translation must
therefore fix \(X\). Its remaining components satisfy
\(\delta Y=t\,\delta V+t^2\delta W\) identically,
so are all zero. For three variables the two distinct
sheets over a generic \(X\) meet precisely at \(V=-X\).
The lifted action preserves this point of each affine line,
since it fixes both values of \(U\) and descends to the
hypersurface. An additive action on the line fixing one
point is trivial. Indeed after centring there, a polynomial
automorphism over the ring in the action parameter must
send the coordinate to a constant unit times itself, with
unit one at the identity. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quadrics81}(ii) and (iii)]
The following elementary congruences use the prime \(q=2857\):
\[
       2^{408}\equiv5^{408}\equiv1,\qquad
       11^{408}\equiv2179\pmod q .
\]
The last residue has order seven. Put \(G=121\cdot4^w\).
At any solution over \(B_K\), the coordinates \(V,W\)
vanish modulo \(M\), while
\[
 X\equiv Y\equiv1\bmod2,\qquad
 X\equiv (G-u)^2/G,\quad Y\equiv(G-u)X\bmod q .
\]
Here \(G-u=96\cdot4^w\) is nonzero modulo \(q\).
In particular \(D\) is a unit modulo \(M\), so the point
over \(K(S)\) is smooth and \(U=u+B/D\) is recovered.
Monicity and normality give \(U,u^2/U\in B_K\).
Reducing \(D(U-u)=B\) shows
\[
                  U\equiv1\bmod2,\qquad U\equiv G\bmod q.
\]

By unique factorisation over \(K\) and the constant ring
calculation we have
\[
 U=C\prod_i f_i^{n_i},\qquad C,u^2/C\in\mathcal O_K.
\]
Modulo \(q\) the factors reduce to \(121,4,1,\ldots,1\).
The norm of \(C\) is a signed product of powers of two
and five. Taking norms of the congruence for \(U\) and
raising to \(408\) yields
\(7\mid(n_0-1)[K:\Q]\), hence \(n_0\equiv1\bmod7\).
Taking norms here means taking determinants modulo \(q\)
of the equality of constants. This works at ramified
primes as well. It already excludes constant solutions.

If the tuple is over \(A_K\), write
\[
       U\equiv u_0(1+JL)\bmod J^2,\qquad
       u_0=C\,25^{n_0}4^{n_1}.
\]
Since \(n_0\ne0\), the coefficient \(L\) is nonzero modulo
\(J\). In \(X=U+u^2/U-2u\) the first coefficient must
vanish. Thus \(u_0=\pm u\), giving
\[
             C=\pm25^{1-n_0}4^{w-n_1}.
\]
Integrality of \(C,u^2/C\) gives \(-1\le n_0\le1\),
hence \(n_0=1\). As all \(f_i\) reduce to one modulo
two, \(C\equiv1\bmod2\) forces \(n_1=w\).
Reduction modulo \(q\) now gives \(C=1\). In particular
\(u_0=u\), and the next coefficient satisfies
\[
                        X\equiv uJ^2L^2\bmod J^3 .
\]
Testing \eqref{eq:jet81} gives every \(Q_j=0\).
Thus \(e\in W_i\).

Conversely choose such exponents with \(n_0=1\), and take
\(C=1\). Then \(U\) is a unit of \(B_\Q\). Take \(V,W\)
independently in \(MJ^3 B_\Q\) when present. Formula
\eqref{eq:param81} gives the two required congruences
for \(X,Y\). The shifted coordinates therefore belong
to \(B_\Q\). The expansion for \(X\) and the fact that
\(Y\equiv0\bmod J^3\) put them in \(A_\Q\), since the
linear tests are over \(\Q\). Each permitted \(U\) gives
a dense set of the remaining parameters, and the free
slot gives infinitely many distinct \(U\) by factorisation.
This proves density. With \(U=f_0 f_1^w,\ V=W=0\)
the congruences suffice for a \(B_\Q\)-point on every
input. All claims follow by inclusion.
\end{proof}

For comparison, the degree four in four variables is optimal
within the following class of presentations from
\cite[Section 440]{Full56}. Write
\[
 X=P(U)/U^s,\qquad
 \sum_{\ell=1}^{a-1} A_\ell(U)Y_\ell=B_0(U)/U^s,
\]
with \(P(0)\ne0,\ \deg P>s>0\), coprime coefficient
list \(A_\ell\), birational projection forgetting \(U\)
and no constant translation in the \(Y\)-coordinates.
On a general line \(Y_\ell=b_\ell X+d_\ell\), the parameter
satisfies \(\sum_\ell A_\ell(b_\ell P+d_\ell U^s)-B_0=0\).
This has degree at least \(\deg P+\max_\ell\deg A_\ell\),
no zero root and no repeated roots. Indeed the polynomial
is primitive and linear in the independent \(b_\ell,d_\ell\)
over the polynomial ring in \(U\), hence irreducible
and generically separable in \(U\). A general line avoids
the exceptional set of the birational projection, which has
codimension at least two in the ambient space. The number
of roots therefore gives the hypersurface degree. Independence
of the \(a-1\) coefficients under constant linear combinations
forces \(\max_\ell\deg A_\ell\ge a-2\). Our presentation
has \(P=(U-u)^2,\ s=1,\ A=(1,-t,-t^2)\) for \(a=4\).
No lower bound of four for arbitrary threefolds follows.
The script \path{checks/check_quadrics81.py} tests the
finite congruences, both specialisations, and the elementary
transformations used in this section.

\subsection{Short inputs in three and four variables}

We can avoid computing \(4^w\) in the presence of a third
variable. Its coefficient will be a code for the input.
A cubic term in the local expansion tests whether that code
divides one of the exponents.

\begin{theorem}\label{th:short81}
For \(a=3,4\) there is a second choice of rings in
Theorem~\ref{th:quadrics81}, common to both dimensions, with
the same quadratic descent in every dimension. There are fixed
polynomials \(H_a(p,\mathbf x)\) over \(\Z\), of degrees
\(3,4\) respectively in the unknowns and at most two in \(p\),
and a positive integer code \(p=p(i,e)\) computable in polynomial
time in the binary length of the pair, such that
\[
 H_a(p(i,e),\mathbf x)=0\text{ has an }R\text{-point}
             \iff e\in W_i\qquad(A_\Q\subseteq R\subseteq A_K).
\]
The geometric and point assertions of
Theorem~\ref{th:quadrics81}(ii),(iii) persist.
For fixed \(i\) and \(l\) the binary length of \(e+1\),
the bit length of \(p\) is at most
\(l+\log_2 l+O_i(\log\log(4l))\).
\end{theorem}

\begin{proof}
Set \(C=30q\). We first construct increasing positive codes
\(p_n\) for \(n\ge1\), all prime to \(C\), no one dividing
another. For each binary length \(k\) let \(r_k\) be the
prime of index \(8k(1+\lfloor\log_2 k\rfloor)^2\)
in the list of primes outside \(C\).
Summation over \(2^j\le k<2^{j+1}\) gives
\(\sum_{k\ge1}1/r_k\le\sum_{j\ge0}1/(8(j+1)^2)<1/4\).
Divide the \(k\)-digit positive integers into consecutive
blocks of \(k\) elements, allowing a short last block.
For block \(b\), numbered from zero, take in order the first
\(k\) integers \(s\) in
\[
 [8\cdot2^{k-1}+4kb,\ 8\cdot2^{k-1}+4k(b+1))
\]
for which \(Cs+1\) avoids the primes \(r_1,\ldots,r_k\).
Fewer than \(4k/4+k=2k\) are lost by the union bound.
Assign these \(s\)'s in order to the block and put
\(p_n=r_k(Cs+1)\).
All intervals at that length lie in
\([8\cdot2^{k-1},16\cdot2^{k-1})\) since \(k\le2^{k-1}\).
Thus codes increase, and within a length their ratio is less
than two. No later length admits the marker prime \(r_k\).
The bound \(r_k=O_C(k\log^3(2k))\) follows from the prime
number theorem. Sieving up to this prime and inspecting one
block takes polynomial time in \(k\).

Let \(b\) be the binary length of \(i+1\). Form \(n\) by
concatenating \(b\) ones, a zero, the \(b\) digits of \(i+1\)
and the digits of \(e+1\). This is injective and adds a fixed
prefix for fixed \(i\). Take \(p(i,e)=p_n\).

Use the same constants \(a_j,b_j,q,T,J\) as before, but set
\[
 \begin{gathered}
 s_j=4^j,\quad d>3s_m,\quad d_j>4d,\quad
 h=s_0+s_1+s_2,\qquad L=6\sum_{j=0}^m n_j T^{s_j},\\
 f_j=a_j(1+6JT^{s_j}+18J^2 T^{2s_j})
          +J^4(b_j-a_j+6T^{d_j-4d}).
 \end{gathered}
\]
The degrees \(d,d_j\) are again distinct powers of seven.
Use a fixed quadratic list in slots \(2,\ldots,m\) representing
in slot two the computably enumerable set of codes \(p(i,e)\)
with \(e\in W_i\). Include a free slot. Define \(\lambda_j\)
on \(L^2\) as before by homogenising with slot zero.
Use only the pair coefficients with indices in
\(\{0,2,\ldots,m\}\), leaving every pair involving slot one
untested. In particular \(T^{s_1+s_2}\) lies in every kernel.
Require expansions of the form
\[
 \gamma+J^2 A_2+J^3 A_3\bmod J^4,\qquad
 \lambda_j(A_2)=0,\quad [T^h] A_3=0,\quad
                       \deg A_2,\deg A_3<d .
\]
The ring and module proofs apply with \(J^4\) in place of
\(J^3\). The leading coefficient in \(T\) is now \(96\),
still divisible by three exactly once. The two square values,
primitivity, odd degrees and independence of the first-order
terms persist, which are all the properties of the factors
used in quadratic descent.

Use \eqref{eq:umbrella81} with \(u=100\) fixed and with
\(V=Mp v,\ W=Mp z\), omitting \(W\) for \(a=3\).
Only the affine scaling changes. As in the proof of
Theorem~\ref{th:quadrics81}, a solution in \(A_K\) yields
\(U=\prod f_j^{n_j}\) with \(n_0=n_1=1\), by the argument
there with \(w=1\). The truncated exponential in \(f_j\)
was chosen so that
\[
 U/u=1+JL+J^2L^2/2\bmod J^3,\qquad
 X=uJ^2 L^2\bmod J^4 .
\]
Indeed \(X/u=(U/u-1)^2/(U/u)\), in which the cubic
coefficient cancels. Thus \(n_2\) is an affirmative code.

Write \(V_j,W_j\) for the coefficients of \(J^j\) in the
reduced expansions of \(V,W\). The linear term of
\(Y=t(X+V)+t^2W\) forces \(V_0=0\), since \(L\ne0\)
modulo \(J\). The quadratic coefficient is \(u^2 W_0 L^2\)
of degree below \(d\), so it contributes no carry. The
cubic coefficient is the remainder modulo \(J\) of
\[
                 u^2(1+W_0)L^3+uLV_2 .
\]
In the integral quotient the coefficients of \(V_2,W_0\)
are divisible by \(p\) over \(\mathcal O_K[1/(10q)]\).
Reduction in \(T\) divides only by powers of two. Thus the
test at \(T^h\) gives
\[
             0\equiv u^2[T^h]L^3=1296u^2n_2\pmod p .
\]
Here the base-four digits of \(h\) pick exactly the six
permutations of the three indices. Since \(p\) is prime to
\(30q\), the rational number \(n_2/p\) is integral at every
prime dividing \(p\), hence is an integer. The construction
of the codes implies \(n_2=p\) and \(e\in W_i\).

Conversely take exponents with \(n_0=n_1=1,\ n_2=p\)
solving the list, and put
\[
 V=-216upJ^2T^{s_1+s_2}+MpJ^4 v',\qquad W=MpJ^4 z',
                  \qquad v',z'\in B_\Q .
\]
Here \(V/(Mp)\) is integral in \(B_\Q\) because
\(T^{s_1+s_2}/q\in\Z[S]\), and its quadratic term is
untested. Thus the new variables belong to \(A_\Q\).
The cubic coefficient of \(Y\) at \(T^h\) is now
\(1296u^2p-6\cdot216u^2p=0\). Its lower coefficients
are zero. The previous congruences give integral shifted
coordinates, and the free slot and \(v',z'\) give density
as before. The normalisation point with \(U=f_0 f_1\)
and \(V=W=0\) still works over \(B_\Q\) on every input.
\end{proof}

\begin{corollary}\label{cor:div81}
For every positive integer \(p\) prime to \(30q\), the equation
\(H_a(p,\mathbf x)=0\) over any of the indicated rings has a
solution exactly when \(p\) divides some code \(p(i,e)\)
with \(e\in W_i\). Thus on these parameters its solvability
set is closed under taking divisors and is complete among
computably enumerable sets under polynomial-time many-one
reductions.
\end{corollary}
\begin{proof}
The forward argument gave \(p\mid n_2\) before using
incomparability. Conversely take an affirmative multiple
\(n_2\) and replace the factor \(p\) by \(n_2\) in
\(-216upJ^2T^{s_1+s_2}\) only. The correction still divides
by \(Mp\) in \(B_\Q\) and cancels the required term.
Enumeration over \(A_\Q\) suffices for every intermediate
ring by the equivalence.
\end{proof}

\begin{example}
The first two codes are \(21256111\) and \(453920491\).
Indeed \(r_1=31\), \(r_2=331\), and the first surviving
integers at these lengths are \(8,16\). Thus
\(31(8\cdot85710+1)=21256111\) and
\(331(16\cdot85710+1)=453920491\).
These illustrate the sequence before restriction to encoded
pairs. At any slot-two code the cancellation uses
\(u=100\) and \(6\cdot216u^2=12960000\).
\end{example}

For fixed \(i\) this is a polynomial-time many-one reduction
even when the equation is written out in full. It does not
give polynomial dependence on \(e\). Indeed no nonconstant
integer-valued polynomial \(P\) positive on the naturals can
give such an antichain under divisibility. If \(D\) clears
its coefficients, then \(P(n)\) divides \(P(n+DP(n))\)
by the binomial theorem, with distinct values for large \(n\).

\begin{corollary}\label{cor:all81}
Given any finite list of number fields, one can choose common
data in each of Theorems~\ref{th:quadrics81} and~\ref{th:short81}
for all the listed fields. In particular no signature or
parity assumption on a prescribed field is needed.
\end{corollary}
\begin{proof}
Choose a prime \(\ell>5\) dividing none of the listed degrees.
Use powers of \(\ell\) for \(d,d_j\). Take a prime \(q>5\)
with \(q\equiv1\bmod\ell\) such that two and five are
\(\ell\)-th powers modulo \(q\). To see existence, take an
integral primitive element of
\(\Q(\zeta_\ell,2^{1/\ell},5^{1/\ell})\).
Outside finitely many primes, a root of its minimal polynomial
modulo \(q\) gives the three desired elements by polynomial
evaluation, including a primitive \(\ell\)-th root. Infinitely
many primes divide values of a nonconstant integer polynomial
\(P\). Indeed take \(a\) with \(P(a)\ne0\) and a product \(N\)
of any finite list of primes. The nonconstant integer polynomial
\(P(a+NP(a)t)/P(a)\) is one modulo each of them and has
values of absolute value greater than one. Thus simple search
for \(q\) terminates.

Choose \(b_0=c^2\) with \(c\) prime to \(30q\) and a
non-\(\ell\)-th power modulo \(q\), possible by cyclicity
and the Chinese remainder theorem. Use \(b_1=(2+15q)^2\)
to keep \(5\nmid b_1\) for every such \(q\).
Replace \(121\) by \(b_0\) in \(G\) and in the congruences
defining \(\alpha,\beta\), and \(96\) there by \(b_0-25\).
This difference is nonzero modulo \(q\), since \(25\) is
an \(\ell\)-th power and \(b_0\) is not. Now raising norms
to \((q-1)/\ell\) kills the sign and the powers of two
and five, while the image of \(b_0\) has order \(\ell\).
It follows that \(n_0\equiv1\bmod\ell\). The rest of both
proofs applies unchanged, using the new \(q\) in the code.
\end{proof}

The dependence on the fields has a concrete reason. Fix
either of the displayed constructions and one input. Choose
an integer \(r\equiv1\bmod2,\ r\equiv G\bmod q\). There
is a positive \(n\) with \(r^n\equiv1\bmod M\).
There is a monic polynomial \(P\in\Z[Z]\) of degree \(n\)
with \(M^nP(-r/M)=(-1)^n\). Indeed the adjustable lower
terms have weights \((-r)^jM^{n-j}\), \(0\le j<n\),
of greatest common divisor \(M\). If \(\theta\) is a root,
\(U=r+M\theta\) is an algebraic unit, by substituting
\((Z-r)/M\) in \(P\) and multiplying by \(M^n\).
With \(V=W=0\), \eqref{eq:param81} now produces a constant
solution over \(\mathcal O_{\Q(\theta)}\) by the two congruences.
Thus one cannot simply remove the degree restriction while
keeping the data of these equations unchanged.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}